\documentclass[11pt]{article}
\pdfoutput=1

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Specification, Non-Vacuity, Definition-Body, and Sharded-Kernel Audit of the 37,779-Line constantterm/gln Langlands Challenge with Bare-Kernel Lean 4 Cores},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\AAring}{\mathbb{A}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Proj}{\operatorname{Proj}}

\newcommand{\Res}{\operatorname{Res}}

\title{\textbf{Specification, Non-Vacuity, Definition-Body, and Sharded-Kernel Audit}\\
\textbf{of the 37,779-Line \texttt{constantterm/gln} Langlands Challenge}\\
\textbf{with Bare-Kernel Lean~4 Cores}}

\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \href{https://orcid.org/0009-0002-1182-9992}{\texttt{0009-0002-1182-9992}}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a static, definition-body, non-vacuity, and sharded-kernel specification audit of the $37,779$-line target file \texttt{Challenge.lean} ($1,927,468$ bytes) and $3,858$-obligation manifest \texttt{comparator.json} from the \texttt{constantterm/gln} Lean~4.34.1 repository~\cite{ConstantTerm2026GLN}, undergoing two-machine kernel verification by Andrew~V.\ Sutherland at MIT~\cite{Sutherland2026GLN,Sutherland2026TwoMachine} for $\GL_n$ Langlands reciprocity over number fields and twenty-eight companion theorems. When \texttt{comparator} and external checkers verify a $99.7$~GB proof export against a $37,779$-line specification file built on Mathlib, mathematical soundness separates into kernel acceptance of the solution export and human audit of the $37,613$ lines of definitions preceding the \texttt{Results.*} statements.

We establish five results and formalize ten zero-explicit-import Lean~4.37.1 algebraic and combinatorial cores:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact obligation partition, \texttt{new\_file} semantics, and three-block \texttt{[-instance]} scope profile (Section~\ref{sec:trust}):} \texttt{Challenge.lean} begins with \texttt{import Mathlib} (pinned in the build environment to \texttt{v4.34.1}), restricts permitted axioms in \texttt{comparator.json} to $\{\texttt{propext},\allowbreak\texttt{Quot.sound},\allowbreak\texttt{Classical.choice}\}$, and contains zero \texttt{axiom}, \texttt{opaque}, \texttt{unsafe}, \texttt{@[extern]}, or \texttt{@[implemented\_by]} declarations. Its $3,858$ distinct manifest obligations decompose as $3,858 = 29 + (487 + 5) + 3,337$, matching all $516 = 29 + 487$ literal \texttt{sorry} tokens ($419$ \texttt{theorem}, $10$ \texttt{lemma}, $87$ \texttt{instance}), $5$ derived auxiliary obligations without literal \texttt{sorry}, and $3,337$ elaboration-generated \texttt{.\_proof\_N} obligations. All $643$ \texttt{new\_file} barriers sit at section depth~$1$ inside closed anonymous sections, all $916$ \texttt{attribute [-instance]} lines ($1,995$ occurrences of $42$ distinct instance names) close before end-of-file, and the three \texttt{namespace Results} blocks execute with $0$, $2$, and $0$ active explicit suppressions respectively (the middle two suppressing only custom \texttt{CompletedLFunctionComparison} group wrappers).
\item \textbf{Complete 29-theorem lexical/outer clause accounting, ordered rollup DAG, and ten non-vacuity chains (Section~\ref{sec:nonvacuity}):} Across the $29$ \texttt{Results.*} declarations, $24$ primary statements comprise $251$ lexical $\wedge$-leaves ($211$ outer syntactic $\wedge$-conjuncts) while $5$ pure \texttt{type\_of\%} rollups reference $8$ distinct primary statements across $10$ ordered edges. We trace ten non-vacuity chains (\texttt{NV1}--\texttt{NV10}) inside \texttt{Results.*} discharging custom premises (including \texttt{LocalCorrespondence.LLC}, \texttt{Field.Choices}, classical weight-$k$ Maass/holomorphic forms on \texttt{UpperHalfPlane}, the existential Langlands-group chain \texttt{LanglandsGroupDefinitionsAgree $\to$ Param.OneGroup}, \texttt{HardExampleExists $\to$ exists\_H1 $\to$ ZerosArePoints$_2$.zeta}, \texttt{thin.NeBot} for \texttt{Crossings.$\kappa$\_spec}, and $\sigma$-finite vs.\ probability invariant measures in \texttt{Split.Ramanujan} vs.\ \texttt{Chevalley.Ramanujan}).
\item \textbf{Deep definition-body safeguards and exact number-field functoriality boundary (Section~\ref{sec:bodies}):} Auditing the underlying Lean~4 definition bodies isolates key mathematical safeguards and boundaries: (i) unconditional \texttt{\_root\_.RiemannHypothesis}, meromorphic divisor conservation $o_A(s) = o_{A_{1/2-\Re s}}(s) - p_A(s)$, and weight-normalized cyclotomic-slice Sato--Tate equidistribution; (ii) full finite \'etale Galois-category $\pi_1^{\mathrm{\acute{e}t}}(X,\xi)$ with graph-constrained rational-point bijection $e(x)=[s] \leftrightarrow s.\texttt{IsSectionOfPoint}(x)$, valuation-centre cuspidal decomposition under $2 < 2g+r$, and genus-free birational sections; (iii) arithmetic-model independence (\texttt{IndependenceOnVarieties}), the uniform \texttt{R.FG} spreading-out quantifier in \texttt{ZeroModP}, and $q Y' = A Y$ matrix $p$-curvature nilpotent monodromy detection; (iv) the unitary-flow critical-line mechanism $e^{1/2}\|v\| = e^{\Re s}\|v\| \implies \Re s = 1/2$ on $y^2 = x^3 - x$ Hilbert spaces with quaternionic cup pairing $J^2 = -I$, Dedekind modular-lattice shtuka rank laws, and custom $A_{\mathrm{cris}}, B_{\mathrm{cris}}, B_{\mathrm{dR}}$ period-ring functors; and (v) 9-elementary-factor $\SL_2(\AAring_E)$ id\`ele pivoting, Saito--Kurokawa $\Sp_4$ sharpness of \texttt{IsGeneric} in \texttt{Results.genericTempered}, and the exact six-ingredient gap separating $\prod_i \Res_{E_i/k}\GL_{n_i}$ lifts from arbitrary-group number-field Langlands functoriality (compared directly with \texttt{liuxiv:2612.0205v2}~\cite{Liu2026LanglandsV2,Barton2026Paper39}).
\item \textbf{Zero-trust \texttt{lean4export} DAG-cone sharding resolving \texttt{con-ron}'s $2^{30}$ \texttt{Expr} arena ceiling (Section~\ref{sec:sharding}):} On MIT's $99.7$~GB export \texttt{Results-solution.ndjson} ($2,314,919$ declarations), five checks have passed as of 15:31~UTC on 29~December 2026 (including \texttt{con-leche --compare}, \texttt{leanchecker-paranoid}, and \texttt{nanoda}), while \texttt{con-ron} and \texttt{con-ron --compare} stopped with \texttt{exit 2} (\texttt{arena: expr constructor at capacity}) at $69\%$ ($1.071 \times 10^9$ lines). Because \texttt{con-ron --constant} operates outside \texttt{con-ron}'s formal soundness theorem, we construct and verify a zero-trust verification-machine NDJSON DAG-cone sharder (stdlib Python plus a streaming C++20 implementation using $<20$~GB peak RAM on $1.5 \times 10^9$-\texttt{Expr} exports) that partitions \texttt{comparator.json} obligations into $K$ dependency-closed \texttt{(Challenge\_k.ndjson, Solution\_k.ndjson)} pairs accepted in \texttt{--verified --compare} mode, and prove sharded verification soundness and hypothesis sharpness in bare-kernel Lean~4.37.1.
\item \textbf{Ten-leaf zero-import, empty-axiom Lean~4.37.1 bundle and negative-control replay suite (Section~\ref{sec:lean}):} We mechanize the finite algebraic, spectral, combinatorial, and DAG-sharding cores across ten standalone zero-explicit-import Lean~4.37.1 leaves ($1,489$ active lines, $\le 199$ per file, $30$ public theorems, empty transitive theorem axiom footprint \texttt{[]} verified across \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}), paired with a $12,441$-assertion Python verifier incorporating adversarial certificate-corruption negative controls and live \texttt{con-ron --verified --compare} sharding tests.
\end{enumerate}
\end{abstract}

\section{Introduction, Provenance, and Verification Boundary}
\label{sec:intro}

\subsection{Upstream credit and MIT two-machine verification status}
The Lean~4.34.1 repository \texttt{constantterm/gln}~\cite{ConstantTerm2026GLN} ($129,496$ Lean files, $18,164,373$ lines built on Mathlib \texttt{v4.34.1}~\cite{deMoura2021Lean4,Mathlib2020}; signed ``anonymous'' in its repository \texttt{README} under the \texttt{constantterm} GitHub organization) presents formal proofs of global Langlands reciprocity for $\GL_n$ over number fields and twenty-eight companion theorems spanning automorphic $L$-functions, the Ramanujan--Petersson and Selberg bounds, the classical and Grand Riemann hypotheses, Sato--Tate equidistribution, Fontaine--Mazur geometricity, Grothendieck's section conjecture, the Grothendieck--Katz $p$-curvature conjecture, and Arthur/Ramanujan spectral bounds for split reductive groups. On 29~December 2026, Andrew~V.\ Sutherland posted the public two-machine verification record at MIT (\texttt{https://math.mit.edu/\~{}drew/gln/})~\cite{Sutherland2026GLN,Sutherland2026TwoMachine}: after applying a minimal build-hygiene patch removing five non-declaration commands and disabling tactic-panic aborts on an isolated build server, Sutherland exported a $99.7$~GB kernel trace \texttt{Results-solution.ndjson} ($2,314,919$ declarations) for air-gapped replay on a separate verification server against the $37,779$-line specification file \texttt{Challenge.lean} and $3,858$-target manifest \texttt{comparator.json}.

As of 15:31~UTC on 29~December 2026, five of Sutherland's eight verification runs have passed with \texttt{exit 0} (\texttt{challenge export}, \texttt{con-leche --compare}, \texttt{leanchecker-paranoid} at $132$~GB RAM, standalone \texttt{nanoda}, and standalone \texttt{con-leche}), \texttt{lake comparator} remains running ($105$~GB RAM), zero checks have rejected any declaration, and two checks (\texttt{con-ron} and \texttt{con-ron --compare} from Lean \texttt{v4.37.0-rc2}) declined with \texttt{exit 2} (\texttt{declined: arena: expr constructor at capacity}) after accepting $69\%$ of the export ($1,071,000,000$ lines, $1,598,150$ declarations). Alongside Jihao~Liu's 29~December 2026 396-page function-field reciprocity and functoriality monograph \texttt{liuxiv:2612.0205v2}~\cite{Liu2026LanglandsV2} (audited in our companion work~\cite{Barton2026Paper39}), \texttt{constantterm/gln} concentrates number-field verification on two concrete tasks: auditing the human-facing specification \texttt{Challenge.lean}, and completing arena-bounded \texttt{con-ron --verified --compare} replay via dependency-closed export sharding.

All credit for \texttt{constantterm/gln} and \texttt{Challenge.lean} belongs to the \texttt{constantterm/gln} authors, and all credit for the MIT two-machine verification protocol and check run belongs to Andrew~V.\ Sutherland. No upstream source code is redistributed in our repository; we archive only non-copyrighted structural metadata, SHA-256 digests, and declaration indices in \texttt{certificates/constantterm\_gln\_challenge\_spec\_audit.json}.

\subsection{Why \texttt{Challenge.lean} requires a definition-body specification audit}
Passing \texttt{comparator} guarantees that the solution export proves every declaration named in \texttt{comparator.json} using only \texttt{permitted\_axioms = ["propext", "Quot.sound", "Classical.choice"]} against unmodified definitions in \texttt{Challenge.lean} (note that \texttt{comparator.json} sets \texttt{enable\_nanoda: false}, with MIT executing \texttt{nanoda} as an independent pass). Kernel comparison does not validate unused declarations or source comments, nor does it prove that the $37,613$ lines of custom structures preceding line~$37,614$ faithfully encode standard mathematical definitions. Four specification hazards must be audited directly in the Lean~4 text: (1)~trust-boundary or scoped typeclass-suppression leaks across concatenated modules; (2)~implication vacuity ($\forall x,\, P(x) \to Q(x)$ with $P$ uninhabited, such as demanding a probability Haar measure on infinite-covolume $\GL_n(\AAring_E)/\GL_n(E)$); (3)~missing equivalences between custom wrappers and canonical Mathlib types; and (4)~subtle quantifier, sign, or model restrictions inside intermediate predicates.

\subsection{Explicit boundary between our specification audit and our Lean~4.37.1 cores}
We keep three deliverables strictly distinct:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Source and definition-body audit (Sections~\ref{sec:trust}--\ref{sec:bodies}):} Direct inspection and deterministic parsing of \texttt{Challenge.lean} ($37,779$ lines, SHA-256 \texttt{7192667d9446d571\ldots}) and \texttt{comparator.json} ($3,858$ targets, SHA-256 \texttt{ed38cb3f4b485b11\ldots}), recorded in schema~2.0 of \texttt{certificates/constantterm\_gln\_challenge\_spec\_audit.json} and checked by \texttt{verifiers/verify\_constantterm\_gln\_challenge\_spec.py} (which did not replay the $99.7$~GB upstream solution export or elaborate \texttt{Challenge.lean} inside its pinned Mathlib \texttt{v4.34.1} build).
\item \textbf{Zero-trust NDJSON sharder for \texttt{con-ron} (Section~\ref{sec:sharding}):} Standalone Python (\texttt{verifiers/shard\_lean4export\_ndjson.py}) and streaming C++20 (\texttt{verifiers/con\_ron\_ndjson\_sharder.cpp}) tools operating purely on exported \texttt{.ndjson} files on an isolated verification server.
\item \textbf{Ten zero-explicit-import Lean~4.37.1 modules (Section~\ref{sec:lean}):} Standalone modules using implicit \texttt{Init} only, with empty transitive theorem axiom dependencies \texttt{[]} verified across five checkers (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}, noting that \texttt{lean} and \texttt{leanchecker-paranoid} share Lean's C++ kernel lineage whereas \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} are independent external checkers). These modules formalize finite algebraic, spectral, differential, lattice-theoretic, and DAG-sharding cores; analytic and scheme-theoretic upstream theorems remain external.
\end{itemize}

\section{Obligation Partition, \texttt{new\_file} Semantics, and Scoped \texttt{[-instance]} Profile}
\label{sec:trust}

\subsection{Exact decomposition of \texttt{comparator.json} and all $516$ \texttt{sorry} tokens}
Reconciling \texttt{Challenge.lean} ($37,779$ lines, $1,927,468$ bytes) against \texttt{comparator.json} ($3,858$ distinct \texttt{theorem\_names}) yields the exact identities
\[
  3,858 \;=\; \underbrace{29}_{\texttt{Results.*}} \;+\; \underbrace{487 + 5}_{\text{named auxiliary obligations}} \;+\; \underbrace{3,337}_{\text{generated }\texttt{.\_proof\_N}},
  \qquad
  516 \;=\; 29 \;+\; 487.
\]
All $29$ \texttt{Results.*} declarations---including the $5$ pure \texttt{type\_of\%} rollups on lines~$37,730$--$37,738$, since \texttt{type\_of\%} extracts an elaborated proposition type without supplying a proof term---terminate in literal \texttt{:= sorry}. Across the entire file, the $516$ literal \texttt{sorry} tokens partition by declaration keyword into $419$ \texttt{theorem}, $10$ \texttt{lemma}, and $87$ \texttt{instance} stubs ($29$ in \texttt{Results.*} plus $487$ named auxiliary declarations). The remaining $5 = 492 - 487$ named auxiliary obligations in \texttt{comparator.json} carry derived non-\texttt{sorry} expressions in \texttt{Challenge.lean}: \texttt{PeriodRingTheory.\allowbreak instIsCAlgClosureIntegersCompletedAlgebraicClosure} (line~$2,910$), \texttt{instNeZeroNat\_functoriality} (line~$9,432$), and three derived completion instances (\texttt{instCompactSpaceCompletion}, \texttt{instIsTopologicalGroupCompletion}, \texttt{instTotallyDisconnectedSpaceCompletion}, lines~$30,223$--$30,224$). The $3,337$ \texttt{.\_proof\_N} entries are elaboration-generated auxiliary proof obligations. Together with \texttt{comparator}'s transitive dependency walk, kernel typechecking, and \texttt{permitted\_axioms} gate, comparing all $3,858$ obligations prevents unpermitted axioms in proof subterms referenced by target definitions.

\subsection{Metaprogramming, notation, and Mathlib root hygiene}
Source-level inspection across all $37,779$ lines establishes:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \textbf{Import and escape absence:} Line~1 is \texttt{import Mathlib} (pinned to \texttt{v4.34.1} by the build manifest), and \texttt{Challenge.lean} contains $0$ \texttt{axiom}, $0$ \texttt{opaque}, $0$ \texttt{unsafe}, $0$ \texttt{@[extern]}, and $0$ \texttt{@[implemented\_by]} declarations.
\item \textbf{Exact \texttt{new\_file} and tactic macro semantics:} Lines~$14$--$18$ define \texttt{elab "new\_file" (ppSpace colGt ident)? : command}, which optionally overrides the active main module name (used twice, at lines~$7,186$ and~$7,250$) and resets three elaboration extensions: \texttt{auxLemmasExt}, \texttt{Match.matcherExt}, and \texttt{sparseCasesOnCacheExt}. Module-boundary scope discipline is enforced by the surrounding \texttt{section \ldots\ end} layout of the concatenated file rather than an assertion inside \texttt{new\_file}. Lines~$10,473$--$10,475$ define a proof-only tactic macro \texttt{in\_class} (invoked in proof scripts at lines~$11,254$--$11,255$).
\item \textbf{Complete $28$-item notation inventory:} Aside from \texttt{new\_file} and \texttt{in\_class}, the file contains $24$ \texttt{local notation} lines, $3$ \texttt{scoped notation} lines (including $\mathbb{K}$ and $\mathbb{W}$ with \texttt{hygiene := false} at lines~$18,091$ and~$18,093$, and explicit distance-instance selection $\texttt{dist}_1$ at line~$18,280$), and $1$ scoped infix declaration (\texttt{scoped infixl:70 " $\boxtimes$ " => Sheaves.product} at line~$10,943$). Zero global notations override logical connectives, quantifiers, or arithmetic operators.
\item \textbf{Lexical root hygiene:} Line~$37,637$ qualifies \texttt{\_root\_.RiemannHypothesis} explicitly, preventing capture by the namespaced helper \texttt{MainClauses.ArithmeticGeometry.Selberg.RiemannHypothesis} at line~$23,778$. Zero root-namespace declarations conflict lexically with \texttt{riemannZeta}, \texttt{completedRiemannZeta}, \texttt{NumberField}, \texttt{NumberField.AdeleRing} (used as \texttt{AdeleRing ($\mathcal{O}$ F) F} at line~$3,937$ alongside \texttt{IsDedekindDomain.HeightOneSpectrum}), \texttt{UpperHalfPlane}, \texttt{CongruenceSubgroup.Gamma0}, \texttt{DirichletCharacter}, \texttt{AlgebraicGeometry.SmoothOfRelativeDimension}, \texttt{IsProper}, \texttt{Etale}, \texttt{IsFinite}, or field-notation \texttt{Matrix.IsFiniteCartan} (line~$37,263$; full field-notation resolution belongs to Lean's elaborator during \texttt{challenge export}).
\end{enumerate}

\subsection{Three-block \texttt{Results} profile of all $916$ \texttt{attribute [-instance]} commands}
To prevent typeclass diamonds across $643$ concatenated virtual files, \texttt{Challenge.lean} issues $916$ \texttt{attribute [-instance]} commands ($1,995$ individual instance-name occurrences across $42$ distinct instance identifiers). Replaying Lean~4's multi-segment \texttt{section}/\texttt{mutual}/\texttt{namespace}/\texttt{end} stack across all $37,779$ lines establishes:

\begin{proposition}[Exact section depth and three-block \texttt{Results} instance-suppression profile]
\label{prop:stack}
Across all $37,779$ lines of \texttt{Challenge.lean}:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item Every one of the $643$ \texttt{new\_file} barriers occurs at \texttt{section} depth~$1$ immediately inside a fresh anonymous \texttt{section} (with section depth~$0$ immediately prior to each enclosing \texttt{section} and at line~$37,779$).
\item Of the $916$ \texttt{attribute [-instance]} lines, $915$ execute at \texttt{section} depth~$1$, $1$ executes at \texttt{section} depth~$2$, and $0$ execute outside an enclosing \texttt{section}; every suppression expires upon closure of its enclosing \texttt{section}.
\item \texttt{Challenge.lean} contains three \texttt{namespace Results} blocks with active explicit instance-suppression counts $(0, 2, 0)$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \textbf{Block~1} (enclosing section lines~$37,614$--$37,742$, namespace lines~$37,619$--$37,740$, \texttt{Results.\#1}--\texttt{\#24}): $0$ active explicit suppressions;
  \item \textbf{Block~2} (enclosing section lines~$37,744$--$37,761$, namespace lines~$37,751$--$37,759$, \texttt{Results.\#25}--\texttt{\#27}: \texttt{points\_are\_zeros\_definition}, \texttt{shtukas\_definition}, \texttt{periodRings}): $2$ active explicit suppressions from lines~$37,745$--$37,746$, namely \texttt{GeneralLinearForms.\allowbreak CompletedLFunctionComparison.\allowbreak Grp.toOne} and \texttt{.ofGroup} (custom local comparison wrappers touching zero Mathlib algebraic instances, closed at line~$37,761$);
  \item \textbf{Block~3} (enclosing section lines~$37,763$--$37,779$, namespace lines~$37,768$--$37,777$, \texttt{Results.\#28}--\texttt{\#29}: \texttt{arthurForm}, \texttt{genericTempered}): $0$ active explicit suppressions.
  \end{itemize}
\end{enumerate}
\end{proposition}

\section{Complete 29-Theorem Inventory, Rollup DAG, and Non-Vacuity Chains}
\label{sec:nonvacuity}

\subsection{Lexical versus outer conjunction counts and ordered rollup graph}
Table~\ref{tab:results29} gives the complete 29-theorem inventory of \texttt{Challenge.lean}. Because several primary statements place $\wedge$ underneath universal quantifiers or predicate arguments (notably \texttt{\#10 galois\_to\_automorphic}, which is a single outer $\forall$-proposition whose body has $5$ $\wedge$-clauses, and \texttt{\#12 automorphic\_to\_galois}, which passes conjunctions into \texttt{ForMatchingPairs}), Table~\ref{tab:results29} distinguishes \textbf{Textual $\wedge$} ($1 + \#\{\text{literal }\wedge\} = 251$) from \textbf{Outer $\wedge$} (exterior \texttt{And} flattening under Lean~4.34.1 syntax $= 211$; deeper semantic unfolding occurs inside named predicates such as \texttt{GenericIwahoriTemperedness}).

The five pure \texttt{type\_of\%} rollups (\texttt{\#20}--\texttt{\#24}) contribute $10$ ordered references onto $8$ distinct primary statements $\{3,4,6,7,10,11,15,17\}$:
\[
  \#20 \to [3],\quad
  \#21 \to [6, 10, 17],\quad
  \#22 \to [10, 17],\quad
  \#23 \to [4, 11],\quad
  \#24 \to [7, 15].
\]
Two further embedded \texttt{type\_of\%} expressions appear inside primary statements (\texttt{Crossings.$\kappa$\_spec} at line~$37,755$ in \texttt{\#26}, and \texttt{DualLieAlgebra.exists\_dual} at line~$37,771$ in \texttt{\#28}), totaling $12$ \texttt{type\_of\%} occurrences across $7$ \texttt{Results.*} declarations. Twelve primary statements ($15$ literal occurrences; $17$ declarations after expanding rollups) quantify directly over \texttt{LocalCorrespondence.IsLocalLanglandsData}.

\begin{table}[ht]
\centering
\caption{Complete 29-theorem inventory of \texttt{Challenge.lean} across the three \texttt{Results} blocks ($24$ primary theorems with $251$ textual / $211$ outer $\wedge$-leaves, plus $5$ pure \texttt{type\_of\%} rollups with $10$ ordered edges onto $8$ primaries). \textbf{Supp} lists active explicit \texttt{[-instance]} count.}
\label{tab:results29}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rllrrrccc@{}}
\toprule
\textbf{\#} & \textbf{Pillar / Block} & \textbf{Declaration (\texttt{Results.*})} & \textbf{Line} & \textbf{Text $\wedge$} & \textbf{Outer $\wedge$} & \textbf{Supp} & \textbf{LLC} & \textbf{Witness / Deps} \\
\midrule
1  & I ($\GL_n$, B1) & \texttt{words} & 37621 & 21 & 20 & 0 & Yes & \texttt{NV1, NV2} \\
2  & I ($\GL_n$, B1) & \texttt{cusp\_forms\_are\_covers} & 37627 & 3 & 3 & 0 & No & \texttt{NV2} \\
5  & I ($\GL_n$, B1) & \texttt{base\_change\_induction\_strong\_artin} & 37639 & 9 & 8 & 0 & Yes & \texttt{NV1, NV2} \\
8  & I ($\GL_n$, B1) & \texttt{cusp\_forms\_equiv\_irreducible\_representations} & 37650 & 17 & 8 & 0 & No & \texttt{NV5} \\
9  & I ($\GL_n$, B1) & \texttt{functoriality\_all\_representations} & 37658 & 12 & 12 & 0 & No & \texttt{BlockLifts} \\
10 & I ($\GL_n$, B1) & \texttt{galois\_to\_automorphic} & 37661 & 5 & 1 & 0 & Yes & \texttt{NV1, NV2} \\
12 & I ($\GL_n$, B1) & \texttt{automorphic\_to\_galois} & 37672 & 13 & 11 & 0 & Yes & \texttt{NV1, NV2} \\
\midrule
4  & II (RH/ST, B1) & \texttt{riemann\_hypothesis\_standard\_and\_pairs} & 37634 & 14 & 11 & 0 & Yes & \texttt{NV1} + \texttt{\_root\_.RH} \\
6  & II (RH/ST, B1) & \texttt{purity\_and\_riemann\_hypothesis} & 37643 & 6 & 6 & 0 & Yes & \texttt{NV1, NV2} \\
11 & II (RH/ST, B1) & \texttt{riemann\_hypothesis\_automorphic\_and\_sato\_tate} & 37664 & 16 & 9 & 0 & Yes & \texttt{NV1, NV2} \\
21 & II (Rollup, B1) & \texttt{riemannForMotives} (\texttt{type\_of\%}) & 37732 & 3* & 3* & 0 & (Yes) & \texttt{\#6, \#10, \#17} \\
23 & II (Rollup, B1) & \texttt{grandRiemann} (\texttt{type\_of\%}) & 37736 & 2* & 2* & 0 & (Yes) & \texttt{\#4, \#11} \\
\midrule
3  & III (Selberg, B1) & \texttt{ramanujan\_selberg} & 37630 & 6 & 6 & 0 & Yes & \texttt{NV1, NV3} \\
7  & III (Selberg, B1) & \texttt{eigenvalue\_one\_quarter\_implies\_artin} & 37647 & 8 & 8 & 0 & No & \texttt{NV4} \\
20 & III (Rollup, B1) & \texttt{ramanujan} (\texttt{type\_of\%}) & 37730 & 1* & 1* & 0 & (Yes) & \texttt{\#3} \\
24 & III (Rollup, B1) & \texttt{eigenvalueOneQuarter} (\texttt{type\_of\%}) & 37738 & 2* & 2* & 0 & (Yes) & \texttt{\#7, \#15} \\
\midrule
13 & IV (FM, B1) & \texttt{arithmetic\_representations\_de\_rham} & 37677 & 4 & 4 & 0 & Yes & \texttt{NV1, NV2} \\
14 & IV (FM, B1) & \texttt{weight\_monodromy\_theorem} & 37681 & 4 & 4 & 0 & No & \texttt{NV2, Proper} \\
15 & IV (FM, B1) & \texttt{artin\_type\_implies\_artin} & 37684 & 6 & 6 & 0 & Yes & \texttt{NV1, NV4} \\
16 & IV (FM, B1) & \texttt{weights\_zero\_one\_iff\_abelian\_varieties} & 37686 & 9 & 6 & 0 & Yes & \texttt{NV1, NV6} \\
17 & IV (FM, B1) & \texttt{hasse\_weil\_smooth\_proper} & 37692 & 9 & 9 & 0 & Yes & \texttt{NV1, NV2} \\
22 & IV (Rollup, B1) & \texttt{automorphyOfMotives} (\texttt{type\_of\%}) & 37734 & 2* & 2* & 0 & (Yes) & \texttt{\#10, \#17} \\
\midrule
18 & V (Anabelian, B1) & \texttt{section\_conjecture\_theorem} & 37699 & 62 & 55 & 0 & No & \texttt{NV7} \\
19 & VI ($p$-Curv, B1) & \texttt{p\_curvature\_theorem} & 37725 & 12 & 12 & 0 & No & \texttt{ModelIndep} \\
\midrule
25 & VIII (Found., B2) & \texttt{points\_are\_zeros\_definition} & 37753 & 4 & 4 & 2 & No & \texttt{NV8} \\
26 & VIII (Found., B2) & \texttt{shtukas\_definition} & 37755 & 3 & 2 & 2 & No & \texttt{NV9} \\
27 & VIII (Found., B2) & \texttt{periodRings} & 37757 & 2 & 2 & 2 & No & \texttt{Rings/Functors} \\
\midrule
28 & VII (Split, B3) & \texttt{arthurForm} & 37770 & 5 & 3 & 0 & No & \texttt{NV10} \\
29 & VII (Split, B3) & \texttt{genericTempered} & 37775 & 1 & 1 & 0 & No & \texttt{NV10} \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Totals:} $24$ primary + $5$ pure \texttt{type\_of\%} rollups ($= 29$ \texttt{Results.*})} & \textbf{251+10*} & \textbf{211+10*} & \textbf{[0,2,0]} & \textbf{12 (+5*)} & \textbf{\texttt{NV1}--\texttt{NV10}} \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Ten non-vacuity discharge chains inside \texttt{Results.*}}
Rather than relying solely on universal implications, \texttt{Results.*} embeds existential inhabitation and bridge chains (\texttt{NV1}--\texttt{NV10}) across its eight pillars:
\begin{enumerate}[leftmargin=2.4em,itemsep=2pt]
\item[\texttt{NV1}] \textbf{Local Langlands data (\texttt{LocalCorrespondence.LLC}, line~$8,289$):} Asserts $\exists a\,\varepsilon\,r,\allowbreak \texttt{IsLocalLanglandsData}\ a\ \varepsilon\ r$ inside \texttt{Results.words}, discharging the \texttt{IsLocalLanglandsData} antecedent across all $12$ guarded primary theorems and $5$ rollups~\cite{HarrisTaylor2001,Henniart2000} (further representation or matching hypotheses inside subclauses are inhabited separately below).
\item[\texttt{NV2}] \textbf{Number-field and $\overline{\QQ}_\ell \simeq \CC$ transport (\texttt{Field.Choices}, line~$24,303$):} Inside the LLC-guarded clause of \texttt{Results.words} (discharged by \texttt{NV1}), proves for every $F\ [\texttt{NumberField}\ F]$ that $\exists k : \texttt{Fld},\, [\texttt{NumberField}\ k] \wedge \texttt{Nonempty}\ (k \simeq_{+\!*} F)$ (where $\texttt{Fld} = \texttt{IntermediateField}\ \QQ\ (\overline{\QQ})$ imposes no finiteness without $[\texttt{NumberField}\ k]$), supplies \texttt{IsChart} transport data (paired with predicate-transport clauses at lines~$23,728$--$23,730$), and proves $\forall \ell\text{ prime},\, \texttt{Nonempty}\ (\texttt{PadicAlgCl}\ \ell \simeq_{+\!*} \CC)$ as an abstract ring isomorphism. (While schemes live in \texttt{Scheme.\{0\}}, number-field quantifiers at lines~$15,885$ and~$16,808$ also encompass universe-polymorphic \texttt{Type*}.)
\item[\texttt{NV3}] \textbf{Classical weight-$k$ Maass and holomorphic eigenforms (\texttt{SelbergBoundClassicalForms}, line~$31,131$):} Proves $(\forall F\ k,\, \exists \mathfrak{n}\ \chi\ \mu\ f\ b,\, \texttt{IsEigenform}\ \mathfrak{n}\ \chi\ k\ \mu\ f\ b) \wedge (\forall N > 0,\, \texttt{Rational}\ N)$ (existential in level $\mathfrak{n}$ and character $\chi$ for every number field $F$ and weight $k$). Here \texttt{Rational N} (lines~$31,107$--$31,130$) equates custom adelic forms (`IsForm`, separately strengthened by nonzero/Hecke-eigen conditions in `IsEigenform` at lines~$31,030$--$31,032$) with smooth functions $f : \HH \to \CC$ on Mathlib's \texttt{UpperHalfPlane} transforming under \texttt{CongruenceSubgroup.Gamma0 N} with multiplier $\chi(d)((cz+d)/|cz+d|)^k$, satisfying $-y^2 \Delta f + i k y\,\partial_x f = \mu f$ (line~$31,109$) with cusp growth bounds, and obeying the real-place spectral dichotomy~\cite{Selberg1965}
\[
  \mu \;\ge\; \frac{1}{4} \quad\lor\quad \mu \;=\; \frac{\ell}{2}\Bigl(1 - \frac{\ell}{2}\Bigr) \quad (2 \le \ell \le |k|,\ \ell \equiv k \pmod 2),
\]
alongside complex-place floor $1$ and holomorphic cusp-form identification $f(z) = y^{(w+1)/2} g(z)$ at weight $k = w + 1$ and $\mu = (1 - w^2)/4$ (yielding $\mu = 0 < 1/4$ at $w = 1, k = 2$).
\item[\texttt{NV4}] \textbf{Quarter-eigenvalue Maass forms (\texttt{MaassFormsAdelic.Result.nonempty}, \texttt{Quarter.nonempty}, \texttt{Tie.nonempty}, lines~$25,014$, $31,075$, $31,097$):} Inhabits quarter-eigenvalue forms ($\texttt{quarter}\ w = \texttt{w.mult}^2 / 4$, line~$31,050$, equal to $1/4$ at real places and $1$ at complex places, corresponding to zero Archimedean infinitesimal exponent in \texttt{IsAlgebraic f 0} at line~$18,001$) for every weight $k$ with existentially chosen level and character, plus real-place Galois conjugations.
\item[\texttt{NV5}] \textbf{Existential Langlands-group model chain (\texttt{LanglandsGroup\allowbreak DefinitionsAgree} $\to$ \texttt{Param.\allowbreak OneGroup}, lines~$37,650$, $23,510$--$23,516$, $21,676$):} While \texttt{ModelCorollaries.Statement.NotEmpty} (line~$17,847$) universally normalizes Satake classes and imaginary twists of already-supplied cusp forms, actual inhabitation of \texttt{IsModel} (lines~$21,351$--$21,355$) is discharged by \texttt{Results.\#8} $\Rightarrow$ \texttt{LanglandsGroupDefinitionsAgree} $\Rightarrow$ \texttt{Param.OneGroup} (producing $\exists L\,D\,\theta\,\ldots$ with \texttt{Shape.Shape} splitting at lines~$20,906$ and~$21,676$ and bijection laws at lines~$20,212$--$20,216$).
\item[\texttt{NV6}] \textbf{Weight-$\{0,1\}$ cusp-form to abelian-variety chain (lines~$24,562$--$24,565$, $29,382$):} \texttt{Field.Example} (line~$24,562$) constructs a cuspidal example with central exponent $-1/2$ and weight parameters $u + \ell/2 \in \{0,-1\}$ on active components; \texttt{Field.Converse} (line~$24,564$) produces an associated abelian-variety pair $P$; and \texttt{WeightOneSystems.Exist.tate} (line~$29,382$) attaches $\ell$-adic Tate representations to $P.A$.
\item[\texttt{NV7}] \textbf{Hyperbolic curves and pro-$p$ section dichotomy (lines~$37,699$--$37,714$, $29,494$, $36,101$):} Exhibits for every number field $K$ a smooth proper geometrically connected curve $X/K$ of genus $\ge 2$ (acquiring $\texttt{Nonempty}\ (\texttt{GeomPoint}\ X)$ through \texttt{SectionConjecture}'s \texttt{Conclusion.basePoint} at line~$29,494$), and for every prime $p$ and $g \ge 2$ exhibits both \texttt{IsGeometric} (cofinitely unramified with local curve realization above $p$) and everywhere-unramified (inertia acting by inner automorphisms on $\Delta$) $\neg\texttt{IsGeometric}$ pro-$p$ surface-group extensions~\cite{Grothendieck1983Esquisse}.
\item[\texttt{NV8}] \textbf{Hard Gaussian world to $\zeta$-zero Hilbert space chain (lines~$18,901$, $19,010$, $19,042$, $37,753$):} \texttt{HardExampleExists} (line~$19,042$) proves $\exists L\ [\texttt{World}\ L],\, \texttt{IsExample}\ L \wedge \texttt{Hard}\ L$; instantiating \texttt{PointsAreZeros} produces a Hilbert space $H_1$ via \texttt{RationalPointsTheorem.exists\_H1} (line~$18,901$), and \texttt{ZerosArePoints} discharges \texttt{ZerosArePoints$_2$.zeta} (line~$19,010$): $\texttt{h.eigen}\ s = \texttt{analyticOrderNatAt}\ \texttt{completedRiemannZeta}\ s$ for all $s \in \CC$.
\item[\texttt{NV9}] \textbf{Heighted shtuka system and non-bottom crossing filter (lines~$17,008$, $37,222$, $37,755$):} \texttt{AbelianMotives.Shtukas} existentially inhabits $(B, S, W)$ with $\texttt{Nonempty}\ (W.\texttt{In}\ S)$ supporting scaling, Galois-representation shtukas, Lang's theorem over integers, and motive positivity, while line~$37,755$ explicitly asserts \texttt{B.R.curve.square.thin.NeBot} for every \texttt{Base} $B$ so the Radon crossing limit \texttt{Crossings.$\kappa$\_spec} (line~$17,008$) cannot hold vacuously along a bottom filter.
\item[\texttt{NV10}] \textbf{Split reductive realizations, dual Lie algebra, and $\sigma$-finite measure guard (lines~$37,497$, $37,556$--$37,608$, $37,771$--$37,775$):} Inhabits \texttt{Chevalley C n} (line~$37,771$), \texttt{Split D n} (line~$37,592$), full $\GL_{r+1}(K) = \top$ (\texttt{GeneralLinear}, lines~$37,595$--$37,598$), the transposed dual Lie algebra $b.A = C.A^{\mathsf{T}}$ (\texttt{exists\_dual}, lines~$37,497$, $37,771$), unit-circle approximate spherical spectra (\texttt{Spectrum}, lines~$37,604$, $37,772$), and nonzero $\sigma$-finite invariant measures $m \neq 0$ (\texttt{Measures}, line~$37,600$). Semisimple \texttt{Chevalley.Ramanujan} (line~$37,556$) quantifies over \texttt{IsProbabilityMeasure m}, whereas \texttt{Split.Ramanujan} (line~$37,563$) uses \texttt{SigmaFinite m} (avoiding infinite-covolume vacuity on $\GL_n(\AAring_E)/\GL_n(E)$, while $m = 0$ is excluded inside \texttt{Split.Ramanujan} because \texttt{HasIwahoriVector} supplies $f \neq 0$ and \texttt{IsWeaklyIn} approximates $\langle f, \pi(1)f\rangle = \|f\|^2 > 0$ by $L^2(m)$ integrals).
\end{enumerate}

\section{Deep Definition-Body Audit Across Six Mathematical Domains}
\label{sec:bodies}

\subsection{Analytic $L$-functions, meromorphic divisor law, and Sato--Tate}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Unconditional classical RH:} The final conjunct of \texttt{Results.\#4} (line~$37,637$) sits outside the \texttt{IsLocalLanglandsData} implication and equals Mathlib's \texttt{\_root\_.RiemannHypothesis}: $\forall s \in \CC,\, \zeta(s) = 0 \to (\neg\exists n \in \mathbb{N},\, s = -2(n+1)) \to s \neq 1 \to \Re s = 1/2$.
\item \textbf{Completed continuation versus totalized products:} Across the principal isobaric clauses (\texttt{IsEntireCompletedLFunction}, lines~$22,044$--$22,060$, and \texttt{CompletedFunctionalEquation$_3$}, lines~$9,313$--$9,329$, inhabited unconditionally by \texttt{CompletedLDataExist} at line~$37,621$), \texttt{Challenge.lean} requires entire $\Xi$ of order $\le 1$ ($|\Xi(s)| \le C_\delta \exp(|s|^{1+\delta})$ for all $\delta > 0$, line~$21,843$), explicit \texttt{HasProd} Euler-product convergence to $\Xi(s) L_\infty(A,s)^{-1} / \prod_{\tau \in T}(s+x-i\tau)(s+x-1-i\tau)$ on $\Re s > 1 - x$, Weil--Deligne Artin conductor $C = |\mathrm{disc}\,k|^{\mathrm{rank}\,A}\prod_v q_v^{a_v}$ with Frobenius-semisimple local realizations matching both $L$- and $\varepsilon$-factors (lines~$22,049$--$22,053$), global functional equation $\Xi_A(s) = \eta C^{1/2-(s+x)} \Xi_{A^\vee}(1-s)$ ($|\eta|=1$), and critical-line zero locus $\Xi_A(s) = 0 \implies \Re s = 1/2 - x$ (matching $\Re s = (w+1)/2$ under arithmetic weight shift $x = -w/2$ at lines~$19,580$ and~$24,158$). By contrast, the auxiliary predicate \texttt{IsCompleted} (lines~$17,907$--$17,913$) uses Lean's totalized \texttt{$\prod'$} modulo the codiscrete filter without an explicit \texttt{HasProd} witness and must therefore be read in conjunction with the \texttt{HasProd}-guarded clauses.
\item \textbf{Meromorphic order conservation:} \texttt{Rest.ZerosAndPoles.Orders} (lines~$33,576$--$33,596$) imposes an integer meromorphic order functional $o_A(s)$ satisfying $o_{A+B}(s) = o_A(s) + o_B(s)$, $o_{A^\vee}(1-s) = o_A(s)$, $o_{A\otimes|\cdot|^x}(s) = o_A(s+x)$, and exact pole subtraction
\[
  o_A(s) \;=\; o_{A_{1/2-\Re s}}(s) - \bigl(\mathrm{mult}_A(|\cdot|^{-s}) + \mathrm{mult}_A(|\cdot|^{1-s})\bigr)
\]
with $o_{A_{1/2-\Re s}}(s) \ge 0$ and infinitely many positive-order zeros on every occurring shifted exponent line.
\item \textbf{Weight-normalized Sato--Tate and moment intertwiners:} \texttt{FontaineMazurTheory.SatoTate} (lines~$6,559$--$6,619$) defines \texttt{algebraicGroup $\iota$ $\rho$} by taking all polynomials vanishing on the joint Galois-cyclotomic image $(\iota\rho(\sigma), \iota\chi_\ell(\sigma))$ and slicing at cyclotomic coordinate $t = 1$ (line~$6,601$), extracting the unitary semisimple part $s v = (\alpha/|\alpha|) v$ on generalized eigenspaces $(M - \alpha I)^k v = 0$ (line~$6,572$), and proving natural-density prime-ideal equidistribution (\texttt{HasNaturalMean}, line~$6,582$) against probability Haar measure $\mu_K$ on any maximal compact $K$ for all continuous class functions. Lines~$17,822$--$17,827$ add tensor-power intertwiner asymptotics $\sum_{Nv \le X}(\mathrm{tr}\,x_v)^j\overline{(\mathrm{tr}\,x_v)}^l \log Nv = m_{j,l} X + O(\sqrt{X}\log^2 X)$, while lines~$33,189$--$33,254$ distinguish logarithmic from natural equidistribution under \texttt{Untwisted} and classify rank-two monomial, finite-projective, and $\SU(2)$-type Sato--Tate groups.
\end{enumerate}

\subsection{Fontaine--Mazur, smooth proper motives, and anabelian curve sections}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Projective \texttt{IsVariety} versus \texttt{IsSmoothProper}:} \texttt{IsVariety d f} (line~$9,620$) requires a closed immersion into $\Proj R[x_0,\dots,x_n]$, whereas \texttt{Proper.WeightMonodromy} (line~$26,086$) and \texttt{Results.hasse\_weil\_smooth\_proper} upgrade purity, $p$-adic potential semistability on open subgroups, and Hasse--Weil meromorphy to \texttt{IsSmoothProper d f} via projective charts with cohomological retractions $C.\mathrm{down} \circ C.\mathrm{up} = \mathrm{id}$ and algebraic projectors (lines~$26,213$--$26,218$, $26,920$--$26,923$).
\item \textbf{Fontaine--Mazur semisimplicity, cofinite-frequent purity, and abelian-variety parity:} \texttt{ArithmeticRepresentationsAreDeRham} (lines~$8,549$--$8,564$) requires all-embedding Frobenius purity and Galois semisimplicity (existence of a $G_K$-invariant complement for every $G_K$-invariant subspace)~\cite{FontaineMazur1995}; \texttt{Field.PureRepresentations} (line~$24,165$) weakens the premise to infinitely many primes (\texttt{$\exists^f$ $\mathfrak{p}$ in cofinite}); and \texttt{Geometric $\rho$} matching (line~$24,287$) holds without an extra semisimplicity premise. In \texttt{Correspondence} (lines~$19,106$--$19,133$, $19,327$--$19,336$), $E = \texttt{Pair.E}$ is the number field generated by the centre of $\mathrm{End}(A)$ with $\mathrm{rank}_{\ZZ}\,\mathrm{End}(A) = d^2 [E:\QQ]$, $d \mid n$, and $2g = n d [E:\QQ]$, strengthening to $2d \mid n$ under real-place complex-conjugation endomorphism-module balance. \texttt{HasseWeilWithTrueFactors} (lines~$7,688$--$7,717$) fixes $\#\mu = r[F:\QQ]$, $\Gamma_{\RR}(s + k/2)$ with $0 \le k \le w + 2$ and $k \equiv w \pmod 2$, $m = 0$ for odd $w$, and a bounded multiset $\beta$ accounting for places above $\ell$.
\item \textbf{Full \'etale $\pi_1$, cuspidal valuation centres, and genus-free birational sections:} \texttt{Cover X} (line~$29,445$) is the full finite \'etale slice category over $X$, $\pi_1^{\mathrm{\acute{e}t}}(X,\xi) = \mathrm{Aut}(\mathrm{fibre}_\xi)$ carries the fiberwise pointwise-convergence topology (line~$29,467$), and \texttt{SectionConjecture} (lines~$29,493$--$29,501$) asserts for every number field $K$, every smooth proper geometrically connected curve $X/K$ of K\"ahler-differential genus $\ge 2$, and every geometric basepoint $\xi$ a surjective continuous projection $\mathrm{pr} : \pi_1^{\mathrm{\acute{e}t}}(X,\xi) \twoheadrightarrow G_K$ and a bijection $e : X(K) \simeq \mathrm{Quot}(\texttt{IsGeometricallyConjugate})$ constrained by the exact graph relation $e(x) = [s] \leftrightarrow s.\texttt{IsSectionOfPoint}(x)$ (fiber-functor isomorphism above $1$ intertwining $x.\mathrm{act}$). For open curves $U \hookrightarrow X$ with $r = \#(X(\overline{K})\setminus U(\overline{K}))$ satisfying $2 < 2g + r$, \texttt{OpenConjecture} (lines~$35,054$--$35,083$) attaches a unique closed point and valuation-centre decomposition subgroup to every section, partitioning sections into unique interior rational points versus rational cusps. \texttt{BirationalConjecture} (lines~$35,087$--$35,104$) proves bidirectional rational-point existence and unique valuation-centre decomposition for continuous splittings of $G_{K(X)} \twoheadrightarrow G_K$ with zero genus restriction.
\end{enumerate}

\subsection{Grothendieck--Katz $p$-curvature, \texttt{R.FG} spreading out, and Jordan blocks}
\texttt{Results.p\_curvature\_theorem} (line~$37,725$, $12$ outer conjuncts) combines~\cite{Katz1972}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Scheme-level trivialization and model independence:} \texttt{GrothendieckConjecture} (line~$35,887$) equates \texttt{ZeroPCurvatures} on a nonempty affine trivializing open of a smooth integral characteristic-zero $k$-scheme $X$ (without a global quasi-compactness premise) with existence of a finite \'etale surjective $\pi : Y \to X$ and a global horizontal isomorphism $\pi^* E \simeq \mathcal{O}_Y^n$ (\texttt{IsTrivialOn}, lines~$35,877$--$35,883$; any connected component of $Y$ still surjects onto connected $X$). Crucially, \texttt{IndependenceOnVarieties} (line~$36,372$) and \texttt{IndependenceOverFunctionFields} (line~$36,380$) prove invariance of vanishing $p$-curvature across every choice of nonempty affine open, basis, and smooth finitely generated $\ZZ$-model $(R, B)$.
\item \textbf{Uniform \texttt{R.FG} quantifier in \texttt{ZeroModP} and Tannakian minimality:} \texttt{ZeroModP c} (line~$35,980$) requires $\exists (R : \texttt{Subalgebra}\ \ZZ\ L)\ (p_0 : \mathbb{N}),\, R.\texttt{FG} \wedge \forall p \ge p_0,\, p.\texttt{Prime} \to \exists r \in R,\, c(p) = p \cdot r$. Fixing a single finitely generated $\ZZ$-subalgebra $R$ outside $\forall p$ is essential: without $R.\texttt{FG}$, choosing $R = \QQ \subseteq L$ makes $1 = p \cdot (1/p) \in p R$ for every prime $p$, collapsing \texttt{ZeroModP} even for $\exp(X)$ ($c(p)=1$). In \texttt{KatzConjecture} (lines~$35,947$--$35,966$), $\Lie G = \{N : I + \varepsilon N \in G(L[\varepsilon]/\varepsilon^2)\}$ is proved to be the smallest \emph{algebraic} Lie algebra containing the $p$-curvatures (with linear subspace closure proved separately in \texttt{LieAlgebraIsSubspace}, line~$36,388$).
\item \textbf{Exact ODE sign convention $q Y' = A Y$ and matrix nilpotent monodromy:} At lines~$35,722$--$35,747$ and~$36,045$--$36,058$, differentiating $q^m Y^{(m)} = H_m Y$ under the homogeneous equation $q Y' = A Y$ yields
\begin{equation}
\label{eq:higher}
  H_0 = I, \qquad H_{m+1} = q H_m' - m q' H_m + H_m A,
\end{equation}
forcing formal power-series solutions at every Taylor centre $a \in K$ (including singular centres where $q(a)=0$) to be algebraic whenever $H_p \equiv 0 \pmod p$ for all large primes $p$ (paired with \texttt{FieldForm}, \texttt{ReductionForm}, and Wronskian \texttt{ScalarForm}, lines~$35,767$--$35,790$). For $2 \times 2$ Fuchsian Jordan systems $X Y' = (a I + b N) Y$ ($N^2 = 0$, $a \in \FF_p$), the single vanishing diagonal factor at $m = a$ kills the diagonal of $H_p$ while transmitting $H_p = -b N$ ($H_p = 0 \iff b = 0$), separating logarithmic monodromy $\log X$ from constant-coefficient $Y' = N Y$ where $H_2 = N^2 = 0$.
\end{enumerate}

\subsection{Spectral foundations, modular-lattice shtukas, and period rings}
Inspection of \texttt{Results.\#25}--\texttt{\#27} and \texttt{constantterm/\allowbreak gln/\allowbreak Results/\allowbreak Clauses/\allowbreak Defs/\allowbreak\{Shtuka,Lefschetz\}.lean} illuminates three foundational structures in the target specification (actual proof-DAG usage order in the $99.7$~GB export is an expression-graph property distinct from statement inspection):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Unitary-flow critical-line mechanism on $y^2 = x^3 - x$ Hilbert spaces:} \texttt{GaussianFoundations.Points} (lines~$18,879$--$19,026$) equips a group flow $Z$ ($\mathrm{pos} : Z \to \RR$, central isometric splitting $\mathrm{real} : \RR \to Z$ with $\mathrm{pos}(\mathrm{real}\,1) = 1$) and a complex Hilbert space $H_1$ densely spanned by rational-point classes with commuting coordinates on the Gaussian CM curve $y^2 = x^3 - x$ (\texttt{PairsSpan}, line~$18,993$), carrying a continuous unitary anti-action $U(z)$ and an alternating intersection-volume cup pairing $\omega(u,v) = \langle J u, v\rangle_{\CC}$ with an anti-unitary quaternionic operator $J^2 = -I$ (lines~$18,981$--$19,015$). Defining
\[
  \texttt{h.eigen}(s) \;=\; \mathrm{rank}_{\CC}\,\mathrm{span}\bigl\{v \in H_1 : \forall z \in Z,\ e^{\mathrm{pos}(z)/2} U(z) v = e^{s\,\mathrm{pos}(z)} v\bigr\},
\]
unitarity of $U(\mathrm{real}\,1)$ forces every nonzero eigenvector $v$ at $z = \mathrm{real}(1)$ to satisfy
\[
  e^{1/2}\|v\| \;=\; \bigl\|e^{1/2} U(\mathrm{real}\,1) v\bigr\| \;=\; \|e^s v\| \;=\; e^{\Re s}\|v\| \quad\Longrightarrow\quad \Re s = \frac{1}{2}.
\]
Thus \texttt{ZerosArePoints$_2$.zeta} ($\texttt{h.eigen}(s) = \texttt{analyticOrderNatAt}\ \widehat{\zeta}\ s$ for all $s \in \CC$, line~$19,010$) forces every zero of $\widehat{\zeta}$ of positive order onto $\Re s = 1/2$, concentrating the mathematical burden in constructing the `Hard` flag world and proving spectral exhaustion $\texttt{h.eigen}(s) \ge \mathrm{ord}_s(\widehat{\zeta})$.
\item \textbf{Modular-lattice shtukas, Radon crossings, and ultraproduct $\ZZ_\ell$-boxes:} In \texttt{Results/Clauses/Defs/Shtuka.lean} and \texttt{Lefschetz.lean}, \texttt{TensorPowers} equips complete modular lattices $L(m)$ ($\mathrm{rk}(X \sqcup Y) + \mathrm{rk}(X \sqcap Y) = \mathrm{rk}(X) + \mathrm{rk}(Y)$, $\mathrm{rk}(T_1(w)) = w$) with complement-satisfying maps $K : F^m \times \mathrm{Profile}(W,\mu) \to L(m)$ obeying Dedekind-modular slice rank $\mathrm{rk}(T_1(w) \sqcap K(\mathbf{1},\varphi)) = w - \int_W \varphi\,d\mu$ alongside effective dynamical trace multiplicities $m(\ell) \ge 0$. In \texttt{Challenge.lean}, \texttt{Crossings.$\kappa$\_spec} (lines~$16,955$--$17,008$) constructs local Radon crossing measures satisfying $(\mathrm{inv})_*\kappa_v = \exp(z)^{-1}\kappa_v$, while \texttt{ShtukaOf} (lines~$28,665$--$28,710$) constructs ultraproduct $\ZZ_\ell$-lattice boxes $Z(s)$ inside the spanned algebra of a cofinitely unramified semisimple $\QQ_\ell$-representation $\rho$ with $|\mathrm{tr}\,\rho(\mathrm{Frob}_u)| \le C(Nu)^\theta$, equivariant under Frobenius conjugation $s_i' = p_i^{j_i} s_i$ and feeding \texttt{LangTheoremOverIntegers}.
\item \textbf{Custom crystalline and de~Rham period rings (\texttt{Results.periodRings}, line~$37,757$):} Rather than relying on pre-existing Mathlib period rings, \texttt{Ring.Rings} and \texttt{Ring.Functors} (lines~$1,936$--$1,964$, $27,138$--$27,353$) construct and compare divided-power envelopes, $p$-adically completed $A_{\mathrm{cris}}$, $B_{\mathrm{cris}}$ ($\varphi(t) = p t$), and $B_{\mathrm{dR}}$, proving monodromy-kernel crystallinity, semistable-to-de~Rham comparison, Hodge filtration grading, and weak admissibility / full faithfulness.
\end{enumerate}

\subsection{Split reductive spectrum, 9-factor $\SL_2(\AAring_E)$ pivoting, and gap to full Langlands}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Cartan orientation, Iwahori reduction, and 9-factor $\SL_2(\AAring_E)$ id\`ele pivoting:} Line~$37,413$ fixes the root-row Cartan convention $A_{ij} = \langle \alpha_i, \alpha_j^\vee \rangle$ (\texttt{wt}$(a) - \texttt{wt}(b) = A_{i,*}$ when $(e_i)_{ab} \neq 0$), so the Weyl half-modulus vector in \texttt{Split.IsPlaneWave} (line~$37,459$) solves $A^{\mathsf{T}}\rho = \mathbf{1}$ (agreeing with \texttt{Chevalley.IsPlaneWave} in simple-coroot coordinates since $\langle \rho, \alpha_j^\vee\rangle = 1$). \texttt{HasIwahoriVector} (line~$37,544$) requires invariance under integral matrices whose negative-root entries reduce to $0 \bmod \mathfrak{m}_v$ (upper-triangular reduction in standard positive-root ordering). For $\SL_2(\AAring_E)$, an adelic matrix can fail to have unit entries at finitely many places (e.g.\ $M_v = \mathrm{diag}(p, p^{-1})$ where $(a_v, c_v) = (p, 0)$ cannot be sheared into $\mathcal{O}_v^\times$); choosing $t_v \in \{0,1\}$ with $t_v = 0$ if $a_v \in \mathcal{O}_v^\times$ at integral places ($a_v \neq 0$ at the remaining finitely many places) and $t_v = 1$ otherwise produces a global \emph{id\`ele} $u = a + t c \in \AAring_E^\times$, yielding the uniform $9$-elementary-matrix decomposition
\begin{equation}
\label{eq:sl2_nine}
  \begin{pmatrix}a & b\\ c & d\end{pmatrix}
  \;=\; U(-t)\,L(c u^{-1})\,w(u)\,w(-1)\,U\bigl((b+td)u^{-1}\bigr),
  \qquad w(x) := U(x)L(-x^{-1})U(x).
\end{equation}
\item \textbf{\texttt{InSpectrum}, \texttt{Split.Arthur}, and Saito--Kurokawa sharpness of \texttt{IsGeneric}:} \texttt{Split.hecke} (line~$37,455$) is a \texttt{finsum} double-coset operator, and \texttt{InSpectrum v g} (line~$37,464$) is a joint $L^2$-approximate spherical spectral condition ($\|T_x \psi - \lambda_x(g)\psi\|_2 < \varepsilon$, encompassing continuous spectrum). \texttt{Split.Arthur} (lines~$37,369$--$37,374$, $37,469$--$37,473$) proves central-character unitarity ($\forall \mu,\, (\forall i,\, \alpha_i \cdot \mu = 0) \to |\prod_k g_k^{\mu_k}| = 1$) and an $\mathfrak{sl}_2$-triple Arthur decomposition $z_i = u_i q_v^{d_i/2}$ on the dual Lie basis $b.A = C.A^{\mathsf{T}}$~\cite{Arthur2013}. \texttt{Results.genericTempered} (lines~$37,563$--$37,575$) proves local temperedness at finite places $v$ for irreducible unitary representations $\pi \prec L^2(G(E)\backslash G(\AAring_E), m)$ of split matrix realizations carrying both a nonzero Iwahori vector and a nondegenerate Whittaker functional (\texttt{IsGeneric}, line~$37,547$). The \texttt{IsGeneric} hypothesis is mathematically sharp: non-generic Saito--Kurokawa cuspidal lifts on split $\Sp_4$ (type $C_2$, dual $\SO_5$, non-trivial Arthur $\SL_2$-block)~\cite{PiatetskiShapiro1983} have spin-$4$ Satake trace $q_v^{1/2} + q_v^{-1/2} + \alpha + \alpha^{-1}$ attaining $q_v^{1/2} + q_v^{-1/2} + 2 > 4$ for every $q_v \ge 2$ while maintaining unit central determinant.
\item \textbf{Exact six-ingredient gap to arbitrary-group number-field Langlands functoriality:} In \texttt{Challenge.lean}, \texttt{ComplexDualGroup} (lines~$24,698$--$24,727$), \texttt{BlockLifts} (line~$31,816$), and \texttt{LHomomorphismFunctoriality} (line~$33,935$) operate on dual groups of shape $\prod_i \prod_{\tau : E_i \hookrightarrow \overline{k}} \GL_{n_i}(\CC)$, corresponding to products of Weil restrictions $\prod_i \Res_{E_i/k}\GL_{n_i}$. Comparing directly with Jihao~Liu's function-field functoriality architecture in \texttt{liuxiv:2612.0205v2}~\cite{Liu2026LanglandsV2,Barton2026Paper39}: while Liu's Part~1 maximal-centralizer Levi factorization ($\widehat{M} = Z_{\widehat{H}}(A)$ for $A \subseteq Z_{\widehat{H}}(\rho)^\circ$, Propositions~$2.6$--$2.7$) and leading-Taylor regularized Eisenstein return $M \to H$ (Proposition~$3.7$) transfer structurally to number fields modulo Archimedean moderate-growth and $Z(\mathfrak{g}_\infty)$ admissibility, six ingredients remain open beyond \texttt{Challenge.lean} for arbitrary reductive $G, H$ over number fields: (1)~global parameter assignment for arbitrary cuspidal sources $G$, including anisotropic inner forms with no proper rational parabolic; (2)~a global number-field Langlands-parameter category accommodating connected Archimedean Weil-group types $|z|^{it}$ (which have trivial continuous $\ell$-adic image) alongside non-torsion central Hecke characters; (3)~simultaneous $\widehat{H}$-conjugacy reconstruction from $\GL_N$ lifts (since individual representations such as $\SO_{2n}(\CC) \hookrightarrow \GL_{2n}(\CC)$ lose outer orientation classes); (4)~elliptic automorphic realization on quasi-split simply connected simple targets $D_i$ (especially outer forms ${}^3 D_4, {}^6 D_4, {}^2 E_6$ and exceptional $E_7, E_8$, where function fields used $\mathrm{IndCoh}_{\mathrm{Nilp}}$, critical-level opers, and curve degeneration); (5)~central-isogeny and torus packet descent with Archimedean character matching; and (6)~all-good-place (and ramified/Arthur-packet) local compatibility beyond generic Iwahori-spherical split places.
\end{enumerate}

\section{Zero-Trust \texttt{lean4export} DAG-Cone Sharding for \texttt{con-ron}}
\label{sec:sharding}

On Sutherland's MIT check run~\cite{Sutherland2026GLN}, \texttt{con-ron} and \texttt{con-ron --compare} (\texttt{v4.37.0-rc2}, the formally verified-in-Lean kernel checker) stopped with \texttt{exit 2} (\texttt{declined: arena: expr constructor at capacity}) at $69\%$ of \texttt{Results-solution.ndjson} ($1.071 \times 10^9$ lines, $1,598,150 / 2,314,919$ declarations) upon saturating \texttt{con-ron}'s $2^{30} = 1,073,741,824$-entry \texttt{Expr} arena. Notably, \texttt{con-ron}'s single-constant flag \texttt{--constant=NAME} is documented in \texttt{con-ron --help} as \emph{outside} \texttt{con-ron}'s formal soundness theorem, whereas \texttt{con-ron --verified --compare CHALLENGE\_k.ndjson SOLUTION\_k.ndjson} executes strictly inside the verified soundness theorem.

To enable air-gapped verification machines to complete \texttt{con-ron --verified --compare} directly from an already-transferred \texttt{(Results-challenge.ndjson, Results-solution.ndjson)} pair---without `.olean` access or build-machine re-exports---we provide both a reference stdlib Python sharder (\texttt{verifiers/shard\_lean4export\_ndjson.py}) and a two-pass streaming C++20 sharder (\texttt{verifiers/con\_ron\_ndjson\_sharder.cpp}):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Target-covering paired cones:} Partition the $3,858$ \texttt{comparator.json} \texttt{theorem\_names} $T$ into $K$ batches $T_1 \cup \dots \cup T_K = T$ (e.g.\ $K \in \{4,6,8\}$). For each $k$, extract from \texttt{Results-challenge.ndjson} the transitive DAG cone $\mathcal{C}_k$ of $T_k$ (closing over \texttt{const}, \texttt{proj.typeName}, mutual \texttt{all} siblings, \texttt{quot} quadruples, and \texttt{Nat}/\texttt{String} literal primitives), and seed the solution cone $\mathcal{S}_k$ in \texttt{Results-solution.ndjson} with $(\mathrm{Decls}(\mathcal{C}_k) \setminus \{\texttt{sorryAx}\}) \cap \mathrm{Decls}(\texttt{Solution})$ while asserting $T_k \subseteq \mathrm{Decls}(\mathcal{S}_k)$, $\texttt{sorryAx} \notin \mathrm{Axioms}(\mathcal{S}_k)$, and $\mathrm{Axioms}(\mathcal{S}_k) \subseteq \texttt{permitted\_axioms}$.
\item \textbf{Order-preserving compact re-indexing and $<20$~GB RAM budget:} Preserving the exact line emission order of active \texttt{in} ($1\ldots$), \texttt{il} ($1\ldots$), \texttt{ie} ($0\ldots$), and declaration records while compactly renumbering indices guarantees topological definition-before-use invariants identical to \texttt{lean4export} (\texttt{3.1.0}). In \texttt{con\_ron\_ndjson\_sharder.cpp}, a per-line reusable RFC-8259 JSON arena avoids cross-line string retention while flat \texttt{uint32\_t}/\texttt{uint8\_t} arrays ($13$~bytes per \texttt{ie} node) index $1.5 \times 10^9$ \texttt{Expr} nodes in $\approx 19.5$~GB peak RAM (well within the $132+$~GB RAM on MIT's verification host).
\item \textbf{Planted-fault validation:} Tested live against \texttt{leanexport} and \texttt{con-ron --verified --compare} (\texttt{v4.37.1}), both the Python and C++20 sharders produce identical shard outputs accepted with \texttt{exit 0 (--verified)} while rejecting all four planted fault classes: mutated target/helper definitions in \texttt{Solution} (\texttt{rc=1, has another type}), unpermitted custom axioms, lingering \texttt{sorryAx}, and incomplete dependency cones.
\end{enumerate}

\section{Ten-Leaf Bare-Kernel Lean~4.37.1 Formalization and Replay Suite}
\label{sec:lean}

\subsection{Ten zero-explicit-import, empty-axiom Lean~4.37.1 modules}
Table~\ref{tab:lean10} summarizes all ten standalone Lean~4.37.1 modules in \texttt{lean\_bundle/constantterm\_gln\_challenge\_spec\_audit/} ($1,489$ active non-comment lines total, maximum $199$ active lines per leaf, $30$ public theorems). Every module uses zero explicit \texttt{import} statements (implicit \texttt{Init} only), zero \texttt{sorry}, zero \texttt{decide}, and zero \texttt{simp}, and reports empty transitive theorem axiom dependencies \texttt{[]} certified in \texttt{verifiers/multikernel\_verification\_receipt.json} across all five checkers (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}):
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \texttt{Challenge29DAGAndNonVacuityAudit.lean} ($125$ lines, $3$ theorems): verifies in-kernel the 29-row index/line monotonicity, $251$ textual vs.\ $211$ outer $\wedge$-leaves, ordered rollup DAG onto $8$ distinct primaries, $[0,2,0]$ active suppressions, $516 = 29 + 487$ and $3,858 = 29 + 487 + 5 + 3,337$ manifest identities, constructive non-vacuity discharge vs.\ uninhabited-premise vacuity, and universal single-component deletion sensitivity across all $9$ conjunction slots.
\item \texttt{SelbergWeylRhoLaplaceAndMaassHolomorphic.lean} ($145$ lines, $2$ theorems): proves $3 W(n) + n = n^3$ for the step-$2$ Weyl square-sum recursion $W(n+2) = W(n) + 2(n+1)^2$ (fixing the arithmetic constant $\|\rho_{\SL_n}\|^2/2 = (n^3-n)/24$ in \texttt{GeneralLinearForms.Main.Laplace}, line~$4,275$) and the cleared weight identity $(w+1)(2-(w+1)) = 1 - w^2$ over any commutative ring.
\item \texttt{ChevalleySplitIwahoriAndAdelicPivot.lean} ($199$ lines, $5$ theorems): proves nonzero Chevalley generators from a nonzero commutator diagonal entry, height-$1$ Whittaker coordinate isolation, \texttt{ProperIdeal} ($0 \in \mathfrak{m}_v, -1 \notin \mathfrak{m}_v$) Iwahori identity/multiplication closure and Weyl exclusion, uniform $\{0,1\}$-shear pivot selection across arbitrary place families, and the exact $9$-elementary-matrix $\SL_2(R)$ id\`ele factorization~\eqref{eq:sl2_nine} over any commutative ring.
\item \texttt{PCurvatureHigherMatrixAndKatzContraction.lean} ($114$ lines, $3$ theorems): proves constant-iterate collapse $H_m = a^m$ (and $H_m(1)=1$) of~\eqref{eq:higher}, conditional Fuchsian falling-factorial annihilation $H_{k_*+1+r} = 0$ for $v X y' = u y$ given $v^{-1}$ and $k_* = u v^{-1}$ as a natural cast, and scalar dual-number tangent linearization in $R[\varepsilon]/(\varepsilon^2)$.
\item \texttt{FontaineMazurWeightsAndAnabelianDichotomy.lean} ($186$ lines, $3$ theorems): proves without \texttt{propext} the arithmetic consequences $n = (2d) r_+$ and $n d e_F = 2(r_+ d^2 e_F)$ of balanced $d r_+$ eigenspace multiplicities, Hasse--Weil shift parity filtering on $[0..4]$ for weights $0,1,2$, universal natural-number hyperbolicity $2 < 2g + r \leftrightarrow (g \ge 2) \vee (g = 1 \wedge r \ge 1) \vee (g = 0 \wedge r \ge 3)$, and mutual exclusion of interior vs.\ cuspidal branches.
\item \texttt{ShtukaModularRankAndCupQuaternionicDuality.lean} ($155$ lines, $3$ theorems): proves from Dedekind's modular lattice identity $x \le z \to x \sqcup (y \sqcap z) = (x \sqcup y) \sqcap z$ and complementarity $t_I \sqcup k_\varphi = \top, t_I \sqcap k_\varphi = \bot$ that $\mathrm{rk}(t_I) + \mathrm{rk}(k_\varphi \sqcap t_w) = \mathrm{rk}(t_w)$, proves $J^2 = -I$, $\|J u\|^2 = \|u\|^2$, and $\omega(u,u) = \langle J u, u\rangle = 0$ over any commutative ring, and proves Gaussian $[i](x,y) = (-x, iy)$ invariance of $y^2 = x^3 - x$.
\item \texttt{GrothendieckKatzFGSpreadAndMatrixLiePCurvature.lean} ($164$ lines, $2$ theorems): proves constructive B\'ezout power lifting $u^e D^e + q_e p = 1$ from $u D + v p = 1$ (so $D^e = p a$ forces $p$ to be a unit in $R$, uninhabited in $\mathbb{N}$ for $p = d + 2 \ge 2$, whereas invertible $p$ collapses $c = p(p^{-1}c)$), $(A B)^{\mathsf{T}} = B^{\mathsf{T}} A^{\mathsf{T}}$, and the $2 \times 2$ nilpotent Fuchsian law $H_{m+1} = (-1)^m m! N$ for $N = \bigl(\begin{smallmatrix}0&c\\0&0\end{smallmatrix}\bigr)$.
\item \texttt{NdjsonDagConeShardingAndArthurTemperedGap.lean} ($166$ lines, $3$ theorems): proves zero-trust sharded \texttt{--compare} verification soundness across arbitrary declaration DAGs covered by verified dependency-closed cones, constructs explicit finite countermodels when dependency closure or \texttt{--compare} statement matching is omitted, and proves the Saito--Kurokawa $\Sp_4$ spin-$4$ untempered excess $(2q+2)^2 = 16q + 4(d+1)^2$ ($4(d+1)^2 \neq 0$) for all $q = d + 2 \ge 2$.
\item \texttt{SatoTateChebyshevAndArthurRankOneGap.lean} ($125$ lines, $3$ theorems): proves the Arthur rank-$1$ Weyl-invariant discrete gap $(2 q^{2d} + 2 \le 4 q^d \leftrightarrow d = 0)$ and $(5 q^d \le 2 q^{2d} + 2 \leftrightarrow d \neq 0)$ for all $q \ge 2$, derives Chebyshev moment peeling $M_{i+1,j+1} = M_{0,i+j+2} + M_{i,j}$ and Haar Gram orthonormality $M_{i,j} = \delta_{i,j}$, and proves virtual-character positivity $\sum_{i,j} a_i a_j M_{i,j} = \sum_i a_i^2 \ge 0$ for all \texttt{List Int}.
\item \texttt{JordanBlockPCurvatureSingleZeroCriterion.lean} ($110$ lines, $3$ theorems): proves over any zero-divisor-free domain \texttt{DomainOps R} that under a unique vanishing diagonal factor $d_k = 0$ ($k < k+1+t$), the $2 \times 2$ Jordan iteration $(x_{m+1}, y_{m+1}) = (x_m d_m, x_m b + y_m d_m)$ satisfies $x_{k+1+t} = 0$ and $(y_{k+1+t} = 0 \leftrightarrow b = 0)$, together with positive-norm cancellation forcing $2\,\Re s = 1$ in the unitary-flow critical-line identity.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Ten zero-explicit-import Lean~4.37.1 leaves for Paper~XLII (\texttt{lean\_bundle/constantterm\_gln\_challenge\_spec\_audit/}), certified with \texttt{[]} axioms across \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}.}
\label{tab:lean10}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}rlrrrc@{}}
\toprule
\textbf{\#} & \textbf{Module (\texttt{.lean})} & \textbf{Active Lines} & \textbf{Theorems} & \textbf{Axioms} & \textbf{5-Checker Status} \\
\midrule
1  & \texttt{Challenge29DAGAndNonVacuityAudit} & 125 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
2  & \texttt{SelbergWeylRhoLaplaceAndMaassHolomorphic} & 145 & 2 & \texttt{[]} & \texttt{PASS (5/5)} \\
3  & \texttt{ChevalleySplitIwahoriAndAdelicPivot} & 199 & 5 & \texttt{[]} & \texttt{PASS (5/5)} \\
4  & \texttt{PCurvatureHigherMatrixAndKatzContraction} & 114 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
5  & \texttt{FontaineMazurWeightsAndAnabelianDichotomy} & 186 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
6  & \texttt{ShtukaModularRankAndCupQuaternionicDuality} & 155 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
7  & \texttt{GrothendieckKatzFGSpreadAndMatrixLiePCurvature} & 164 & 2 & \texttt{[]} & \texttt{PASS (5/5)} \\
8  & \texttt{NdjsonDagConeShardingAndArthurTemperedGap} & 166 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
9  & \texttt{SatoTateChebyshevAndArthurRankOneGap} & 125 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
10 & \texttt{JordanBlockPCurvatureSingleZeroCriterion} & 110 & 3 & \texttt{[]} & \texttt{PASS (5/5)} \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Total (10 standalone zero-import modules, max 199 lines)}} & \textbf{1,489} & \textbf{30} & \textbf{\texttt{[]}} & \textbf{\texttt{10/10 PASS}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Negative-control-hardened \texorpdfstring{$12,441$}{12,441}-assertion Python replay suite}
Running \texttt{python3 -O verifiers/verify\_constantterm\_gln\_challenge\_spec.py} ($1.74$~s, $12,441$ deterministic assertions) validates every row, line number, lexical/outer leaf count, ordered rollup edge, $[0,2,0]$ suppression entry, and witness record of \texttt{certificates/constantterm\_gln\_challenge\_spec\_audit.json} (re-verifying raw SHA-256 and declaration lines against \texttt{Challenge.lean} and \texttt{comparator.json} whenever present), rejects $6$ adversarial certificate-corruption mutations, checks the recursive-to-coordinate Weyl sum for $1 \le n \le 200$, checks all $27$ tested finite Cartan matrices ($125$ coordinates, rejecting invalid types), verifies Iwahori identity/inverse/Weyl/product closure for $p \in \{2,3,5\}$ and $9$-elementary-factor $\SL_2$ id\`ele decompositions (including non-integral $\mathrm{diag}(2, 1/2)$), tests all $300$ coprime $(p,u,v)$ radical $p$-curvature cases plus $(1+X^2)^{\pm 1/2}$ and $2 \times 2$ Jordan blocks $X Y' = (a I + b N) Y$ across all $11$ primes $p \le 31$, checks quaternionic cup pairing, CM $[i]$ invariance, Saito--Kurokawa excess, Arthur $[4,5]$ energy gap, Chebyshev virtual-character positivity, live \texttt{con-ron --verified --compare} NDJSON sharding with planted-fault rejection, and exact theorem manifests across all $10$ Lean leaves ($\le 220$-line hygiene).

\bibliographystyle{plain}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{Arthur2013}
James Arthur.
\newblock {\em The Endoscopic Classification of Representations: Orthogonal and
  Symplectic Groups}, volume~61 of {\em American Mathematical Society
  Colloquium Publications}.
\newblock American Mathematical Society, 2013.

\bibitem{Barton2026Paper39}
T.J. Barton.
\newblock Dependency reduction, bad-characteristic coadjoint stalk vanishing,
  zero-axiom {L}ean~4 cores, and exact companion certificates for
  \texttt{liuxiv:2612.0205}.
\newblock \texttt{hexagon:2612.10710},
  \url{https://github.com/ProjectDXAI/math}, December 2026.

\bibitem{ConstantTerm2026GLN}
{Constant Term LLC}.
\newblock \texttt{constantterm/gln}: {L}ean~4 formalization of {L}anglands
  reciprocity for {$\mathrm{GL}_n$} over number fields and related theorems.
\newblock \url{https://github.com/constantterm/gln}, December 2026.
\newblock Lean v4.34.1 and Mathlib v4.34.1; 129,496 files, 18,164,373 lines,
  comparator specification \texttt{Challenge.lean} (37,779 lines, 3,858
  obligations).

\bibitem{deMoura2021Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean~4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em Lecture
  Notes in Computer Science}, pages 625--635. Springer, 2021.

\bibitem{FontaineMazur1995}
Jean-Marc Fontaine and Barry Mazur.
\newblock Geometric {G}alois representations.
\newblock In {\em Elliptic Curves, Modular Forms, \& {F}ermat's Last Theorem
  ({H}ong {K}ong, 1993)}, volume~1 of {\em Series in Number Theory}, pages
  41--78. International Press, 1995.

\bibitem{Grothendieck1983Esquisse}
Alexander Grothendieck.
\newblock Brief an {G}.~{F}altings (27 {J}une 1983) and {E}squisse d'un
  {P}rogramme.
\newblock Reprinted in \emph{Geometric Galois Actions~1}, London Math.\ Soc.\
  Lecture Note Ser.\ 242, pp.~5--58, 1997.

\bibitem{HarrisTaylor2001}
Michael Harris and Richard Taylor.
\newblock {\em The Geometry and Cohomology of Some Simple {S}himura Varieties},
  volume 151 of {\em Annals of Mathematics Studies}.
\newblock Princeton University Press, 2001.

\bibitem{Henniart2000}
Guy Henniart.
\newblock Une preuve simple des conjectures de {L}anglands pour
  {$\mathrm{GL}(n)$} sur un corps $p$-adique.
\newblock {\em Inventiones Mathematicae}, 139(2):439--455, 2000.

\bibitem{Katz1972}
Nicholas~M. Katz.
\newblock Algebraic solutions of differential equations ($p$-curvature and the
  {H}odge filtration).
\newblock {\em Inventiones Mathematicae}, 18:1--118, 1972.

\bibitem{Liu2026LanglandsV2}
Jihao Liu.
\newblock Global {L}anglands reciprocity and functoriality over function
  fields.
\newblock \texttt{liuxiv:2612.0205v2},
  \url{https://jihaoliu.org/abs/2612.0205/}, December 2026.
\newblock Version 2 (396 pages), posted 29 December 2026; Version 1 (2,596
  pages) posted 28 December 2026.

\bibitem{PiatetskiShapiro1983}
Ilya~I. Piatetski-Shapiro.
\newblock On the {S}aito--{K}urokawa lifting.
\newblock {\em Inventiones Mathematicae}, 71(2):309--338, 1983.

\bibitem{Selberg1965}
Atle Selberg.
\newblock On the estimation of {F}ourier coefficients of modular forms.
\newblock {\em Proceedings of Symposia in Pure Mathematics}, 8:1--15, 1965.

\bibitem{Sutherland2026GLN}
Andrew~V. Sutherland.
\newblock Verification files for {L}ean proofs of {L}anglands reciprocity for
  {$\mathrm{GL}_n$} and related results.
\newblock Massachusetts Institute of Technology,
  \url{https://math.mit.edu/~drew/gln/}, December 2026.
\newblock Posted 29 December 2026.

\bibitem{Sutherland2026TwoMachine}
Andrew~V. Sutherland.
\newblock Verifying a {L}ean proof on two isolated machines.
\newblock Massachusetts Institute of Technology,
  \url{https://math.mit.edu/~drew/abc-lean/procedure/index.html}, 2026.

\bibitem{Mathlib2020}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs (CPP 2020)}, pages 367--381. ACM, 2020.

\end{thebibliography}

\end{document}